\documentclass[11pt]{article}
\newcommand{\shorttitle}{The spectrum of consecutive powers}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[a4paper,top=25mm,bottom=25mm,left=25mm,right=25mm,headheight=23pt,headsep=6mm]{geometry}
\usepackage{needspace}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,enumitem,xcolor,fancyhdr}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{lmodern}}
\usepackage{microtype}
\usepackage[colorlinks=true,breaklinks=true]{hyperref}
\definecolor{ink}{HTML}{142E47}
\definecolor{sea}{HTML}{006863}
\definecolor{rulecol}{HTML}{98B7B7}
\hypersetup{urlcolor=sea,citecolor=sea,linkcolor=sea}
\setlist{leftmargin=1.6em,itemsep=2pt,topsep=3pt}
\allowdisplaybreaks[2]
\newtheoremstyle{main}{8pt}{8pt}{\itshape}{}{\bfseries\color{sea}}{.}{.45em}{}
\theoremstyle{main}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}

\newcommand{\diag}{\operatorname{diag}}

\renewcommand{\headrule}{\hbox to\headwidth{\color{rulecol}\leaders\hrule height .45pt\hfill}}
\hypersetup{pdftitle={The Bugeaud--Laurent spectrum problem for consecutive powers},pdfauthor={Cheng Huang},pdfsubject={Diophantine approximation}}

\newcommand{\distZ}[1]{\|#1\|_{\R/\Z}}

\newcommand{\Pl}{\mathcal P}
\def\ProofURL{https://github.com/woznickiainslie141-dot/bugeaud-laurent-lean/tree/43d9d451ea8ce1c7f36692edc2c5f443e524a468}
\begin{document}
\begin{center}
{\LARGE\bfseries\color{ink}The Bugeaud--Laurent spectrum problem\\[2pt] for consecutive powers\par}
\vspace{6pt}
{\large Cheng Huang\par}
\end{center}
\begin{abstract}
For every positive integer $d$, the ordinary exponent of simultaneous
approximation to the first $d$ powers of a transcendental real number
has spectrum $[1/d,\infty]$. This answers the spectrum question of
Bugeaud and Laurent. We control nonzero polynomial values at rational
approximants to a typical real number by a triangular change of basis
and a descent on the number of coefficients. An interval estimate
then permits the construction of a point of any prescribed finite order.
The main theorem has been formalized in Lean 4.
\end{abstract}

\section{The spectrum problem}
Write $\distZ{z}=\min_{a\in\Z}|z-a|$. For $x,t\in\R$, let
$\mathsf F_d(x,t)$ mean that for every $Q\in\N$ there is a
$q\in\N$ with $q>Q$ such that
\[
 \forall\,1\le i\le d\quad\exists\,p\in\Z\qquad
      |qx^i-p|\le q^{-t}.
\]
Put $\lambda_d(x)=\sup\{t\ge0:\mathsf F_d(x,t)\}$ in $[0,\infty]$.
For $b\in\R$, write $\mathsf E_d(x,b)$ if $\mathsf F_d(x,t)$
holds for every real $t<b$ and fails for every real $t>b$.
This leaves the inequality at $t=b$ open.

\begin{theorem}\label{main}
For every $d\in\N$ with $d\ge1$ the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every real $x$ transcendental over $\Q$ satisfies $\mathsf F_d(x,1/d)$.
\item For every real $b\ge1/d$ there is a real $x$ transcendental over
$\Q$ satisfying $\mathsf E_d(x,b)$.
\item There is a real $x$ transcendental over $\Q$ satisfying
$\mathsf F_d(x,t)$ for every real $t$.
\end{enumerate}
\end{theorem}
Thus the spectrum is exactly $[1/d,\infty]$ for each fixed $d$.
The witness in \textup{(ii)} may depend on both $d$ and $b$.
This answers \cite[Problem 5.5]{BL}, Problem 5 of the preprint.
For earlier ranges see \cite{B,Sch,BB,BY,SST}. In particular
for $d\ge2$, \cite[Theorem 2.1]{BB} covers $[(d+4)/(3d),\infty]$ and
\cite{BS} settles $d=3$.

Write $H(P)$ for maximum coefficient height and use the maximum
norm on tuples. We write $|\cdot|$ for length or Lebesgue measure.
The following construction suffices for the finite part.
\begin{proposition}\label{target}
Given $d\ge1$ and $w\ge d$, there is a transcendental $x\in(0,1)$
such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $|x-p/q|\le q^{-w-1}$ for arbitrarily large positive
integers $q$ and suitable integers $p$.
\item For every $\eta>0$, all sufficiently large $H$ and all
nonzero integer $P$ with $\deg P\le d$ and $H(P)\le H$,
one has $|P(x)|>H^{-w-\eta}$.
\end{enumerate}
\end{proposition}
\begin{proof}[Deduction of Theorem~\ref{main}]
For the universal lower bound put $M^d+1$ successive orbit points
of $(x,\ldots,x^d)$ modulo one in $M^d$ equal boxes. Their differences
give $1\le q\le M^d$ and errors at most $1/M\le q^{-1/d}$.
For irrational $x$, the selected $q$ cannot stay bounded.

Given $1/d\le b<\infty$, take $w=d(1+b)-1\ge d$. The denominators
$q^d$ from (i) give errors at most $C_d q^{d-w-1}=C_d(q^d)^{-b}$,
by using numerators $q^{d-i}p^i$. A fixed constant is absorbed by
every exponent smaller than $b$. Hence $\lambda_d(x)\ge b$.

Conversely, suppose there are arbitrarily large denominators $Q$
with integers $u_i$ satisfying $|Qx^i-u_i|\le Q^{-b'}$ for all
$i$, where $b'>b$. Use the values of $\sum_{i=1}^d a_i u_i$
modulo $Q$ for $0\le a_i\le\lfloor Q^{1/d}\rfloor$.
There are more tuples than residues. Subtracting two tuples and
choosing the constant term gives a nonzero polynomial $P$ with
\[
 a_0Q+\sum_{i=1}^d a_i u_i=0,\quad H(P)\le C_d Q^{1/d},
 \quad |P(x)|\le d Q^{1/d-1-b'}.
\]
Here $|u_i|\le 2Q$, so $C_d=2d$ suffices. This contradicts (ii)
with $H=C_dQ^{1/d}$ and $0<\eta<d(b'-b)$.

Finally a Liouville number in $(0,1)$ gives infinity by the same
power construction. Alternatively, intersect successively the open
dense sets $\bigcup_{q>j,p\in\Z}\{|x-p/q|<q^{-j}\}$ for
$j=1,2,\ldots$ and the complements of all algebraic points inside
$(0,1)$, using nested closed intervals of positive length tending
to zero. Each union contains the rationals. This gives the required
transcendental point without a transcendence criterion.
\end{proof}

\section{An interval estimate using minors}\label{nondiv}
We include a one-dimensional version of the marking argument in
\cite{K}. Using rectangular matrices will let us retain every
coefficient row. Fix a compact interval $I$ of positive length.
\begin{lemma}\label{good}
If $f$ is the maximum of the absolute values of finitely many real
polynomials of degrees at most $D\ge1$, then on every nondegenerate
subinterval $J$, for $0<u<1$,
\[
 |\{y\in J:f(y)<u\sup_J f\}|\le C_D u^{1/D}|J|.
\]
\end{lemma}
\begin{proof}
The assertion is immediate for zero supremum. Choose a coordinate
attaining the largest supremum. If the displayed set has relative
length $v>0$, choose $D+1$ points in it separated by
$v|J|/(3(D+1))$. Indeed the forbidden neighborhoods of at most $D$
previous choices have total length less than $v|J|$.
Lagrange interpolation of the chosen coordinate on $J$ gives
$1\le(D+1)u(3(D+1)/v)^D$.
\end{proof}

\begin{lemma}[Marking]\label{mark}
Let $\Pl$ be a poset with chains of size at most $m$. For each
$s\in\Pl$ let $f_s$ be a continuous nonnegative function on $I$
obeying the conclusion of Lemma~\ref{good} on subintervals with
common constants. Assume $\sup_I f_s\ge1$ for all $s$. For
$0<u<1$, outside a set of outer length at most $C_{D,m}u^{1/D}|I|$,
there is a chain $\mathcal C$ (possibly empty) with
\[
  u\le f_s(y)\le1\quad(s\in\mathcal C),\qquad
  f_t(y)\ge1\quad(t\notin\mathcal C\text{ comparable to all of }\mathcal C).
\]
\end{lemma}
\begin{proof}
Induct on $m$, starting with zero. Select the first dyadic
descendants $J$ of $I$ on which some function has supremum $<1$.
Here first means that every proper ancestor fails this condition.
These closed intervals have disjoint interiors. They cover every
point where some $f_s(y)<1$, by continuity and shrinking dyadic
lengths. Elsewhere take the empty chain. Write $P$ for the parent
of a selected $J$, and choose $s$ with $\sup_J f_s<1$.
All functions have supremum at least one on $P$.
Apply the induction hypothesis on $P$ to the elements comparable
to $s$ other than $s$, whose chains have size at most $m-1$.
Exclude also $f_s<u$ on $P$, at a cost at most
$C_D u^{1/D}|P|$. On the remaining portion of $J$ insert $s$
in the chain. Every outside element still comparable belongs
to the smaller poset and satisfies the required bound.
Sum using $\sum_J |P|=2\sum_J |J|\le2|I|$, counting parents
with multiplicity. This proves the induction.
\end{proof}

For a real matrix $B$ with $k$ columns and at least $k$ rows let
$[B]_k$ be the maximum absolute value of its $k$-row minors.
For a rational $k$-plane $V$ in $\Q^m$, choose an integer
$m\times k$ frame $B_V$ spanning it with $[B_V]_k$ least, by
well ordering. For any other integer frame $B$ of the same
space, $B=B_V U$ with $U$ rational invertible and
$|\det U|\ge1$. Thus $[gB_V]_k\le[gB]_k$ for every real $g$.
Use the empty minor one for dimension zero.
\begin{proposition}[Small vectors]\label{qnd}
Suppose $g(y)$ has $m$ columns, at least $m$ rows and polynomial
entries of degree $\le D_0$ on $I$. Assume for some $\rho>0$
and every rational $k$-plane $V$, $1\le k\le m$,
\[
             \sup_I [g(y)B_V]_k\ge \rho^k.
\]
Then for $0<\theta<\rho$,
\[
 \big|\{y\in I:\exists\,0\ne a\in\Z^m,\ 
                 \|g(y)a\|_\infty<\theta\}\big|
       \le C(\theta/\rho)^\alpha |I|
\]
with $C,\alpha>0$ depending only on $m,D_0$.
\end{proposition}
\begin{proof}
Use nonzero rational planes ordered by inclusion, and
$f_V=[gB_V]_k/\rho^k$. These obey Lemma~\ref{good} with
$D=\max(1,mD_0)$. If $\theta\ge\rho/m$, enlarge the constant
and use the trivial estimate. Otherwise mark with $u=m\theta/\rho$.
At a marked point suppose such $a$ exists. In the marking chain
take the last $V$ not containing $a$, including the zero space
at the start. Put $W=V+\Q a$. It is comparable to the entire
chain, since the next space, if any, contains $a$. For $k=\dim V$,
minimality of the frame and expansion in the last column imply
\[
 f_W\le(k+1)\|g a\|_\infty f_V/\rho<u
\]
where $f_0=1$. This contradicts marking in both cases $W\in\mathcal C$
and $W\notin\mathcal C$. The short vector set is measurable as
a countable union.
\end{proof}

\section{A metric subspace estimate for rational polynomial matrices}

\begin{lemma}\label{generic}
For almost every $x\in(0,1)$, simultaneously for every $m\ge1$,
every $m\times m$ integral polynomial matrix $A(T)$ with determinant
not identically zero and every $\varepsilon>0$, the nonzero
integer vectors satisfying
\[
                 \prod_{i=1}^m |(A(x)a)_i|\le\|a\|_\infty^{-\varepsilon}
\]
are contained in a finite union of proper rational subspaces
and a finite set.
\end{lemma}
\begin{proof}
Remove all algebraic $x$. We first treat fixed rational weights
$b_1,\ldots,b_m$ of positive sum and the tests
\begin{equation}\label{weights}
                 |(A(x)a)_i|\le e^{-b_i t},\qquad t\in\N .
\end{equation}
The conclusion we need is that all solutions at sufficiently large
times belong to a single proper rational subspace.

For every nonzero rational $k$-plane $V$ maximize the sum of $k$
row weights among the $k$-row minors of $A(T)B_V$ not identically
zero. Denote the maximum by $\sigma(V)$. Suppose first that
$\sigma(V)>0$ for every $V$. As these sums take only finitely
many values, choose $\delta>0$ such that $\sigma(V)>k\delta$
for all $V$. On $I=[0,1]$ apply Proposition~\ref{qnd} to
\[
                 g_t(y)=\diag(e^{(b_i-\delta)t})A(y).
\]
A maximizing minor before scaling is a nonzero integer polynomial
of bounded degree, hence has supremum at least a fixed positive
constant by interpolation at fixed distinct points of $I$.
After scaling its supremum is at least one for large $t$,
uniformly in $V$. The tests give norm $\le e^{-\delta t}$.
Taking $\rho=1,\theta=e^{-\delta t/2}$ and summing the estimated
measures, almost every $x$ has no nonzero solutions for all
sufficiently large $t$. This holds simultaneously for every such
positive system, since the data are countable.

For those same $x$, reduce the general positive-total case by
induction on $m$. The first case suffices in dimension one.
Otherwise choose $V$ with $\sigma(V)\le0$ of dimension
$1\le k<m$. Take maximizing rows $I$ and put
$M=(A B_V)_I$, $D=\det M\ne0$. For $j\notin I$ the row
\[
      C_j=D A_j-\sum_{i\in I} D_{ji} A_i
\]
vanishes on $V$, where $D_{ji}$ replaces row $i$ of $M$ by
$(A B_V)_j$. If $D_{ji}\ne0$ then $b_i\ge b_j$ by maximality.
Thus $|C_j(x)a|\ll_x e^{-b_jt}$. The rows are independent over
$\Q(T)$ by the coefficient $D$ on each distinct nonpivot row.
Take a rational complement with basis matrix $B'$ and a positive
integer $h$ such that every integral $a$ has
$ha=B_V v+B' u$ with integral coordinates $v,u$, by clearing
the inverse of the fixed basis. We may use integral $B'$.
Then $(C_j B')_{j\notin I}$ is invertible over $\Q(T)$ and
its tests on $u$ hold up to constants. The remaining weights
sum to $\sum b_i-\sigma(V)>0$. Decrease each by a small rational
amount, absorbing constants at late times. Induction puts $u$
in a proper rational subspace. Its preimage in the original
coordinates is proper, proving the claim.

For the product assertion let $t=\lfloor\log\|a\|_\infty\rfloor$
be large. All $-t^{-1}\log|(A(x)a)_i|$ are at least $-2$
eventually, with zero rows assigned $+\infty$. Their sum is at
least $\varepsilon$. Cap them at $2m+2$, retaining sum at least
$\min(1,\varepsilon)$, then round down on a fixed rational mesh
of width $<\min(1,\varepsilon)/(2m)$. This gives finitely many
positive-total systems of the form \eqref{weights}, and proves
the result. The countable choice of systems works for every
real $\varepsilon>0$.
\end{proof}

\section{A nonzero evaluation at a rational center}
Fix a transcendental $x$ in the common full measure set of the
proof of Lemma~\ref{generic}. Here and
throughout let $z=p/q\in[0,1]$, $(p,q)=1$, $q>0$, with
$|z-x|\le q^{-2}$. All statements about large $q$ are along
\emph{all} such rationals.
\begin{lemma}\label{center}
For any fixed row $D(Z)$ of $m\ge1$ integer polynomials and
$\eta>0$, for all sufficiently large $q$ and all integer $a$
with $D(z)a\ne0$, $H=\|a\|_\infty$,
\[
                   |D(z)a|\ge H^{1-m}(qH)^{-\eta}.
\]
\end{lemma}
\begin{proof}
Induct on $m$. The zero row is vacuous. In dimension one
$D_1(z)\to D_1(x)\ne0$, giving the assertion. Suppose it fails
along $q\to\infty$ at dimension $m>1$. Order the coordinates
so $D_1(x)\ne0$. Let $C$ bound the degrees, take $L\ge\max(1,C)$
and write $N=L-C+1$. We will fix $L$ large in terms of $C,\eta$.
Lift to the integral vector
\[
             Y_{ij}=q^L z^j a_i,\qquad 1\le i\le m,\quad 0\le j\le L.
\]
Its norm is $q^L H$. A row polynomial of degree at most $L$
in $Z$ acts by its coefficients on this vector, giving $q^L$
times its value at $z$ applied to $a$. Write $u=T-Z$ and let $e_i$ denote the coordinate rows. Take the $m(L+1)$ rows
\begin{align*}
 u^j D(Z)&\quad(0\le j<N),\\
 u^j e_1&\quad(N\le j\le L),\\
 u^j e_i&\quad(2\le i\le m,\ 0\le j\le L).
\end{align*}
Their coefficients form an integer polynomial matrix in $T$.
At $T=x$ eliminate the unrestricted coordinates $i\ge2$.
Modulo $u^N$ the remaining first $N$ rows are triangular with
diagonal $D_1(x)$, since $D_1(Z)=D_1(x-u)$. The remaining $C$
powers complete the basis. Thus Lemma~\ref{generic} applies.

At $T=x$ the factor from each shift is at most $q^{L-2j}$.
For each $j$ there are exactly $m$ rows of that shift, and
$\sum_{j=0}^L(L-2j)=0$. Consequently
\[
 \prod_{\rm rows}|\text{value on }Y|
   \le |D(z)a|^N H^{(m-1)(L+1)+C}
   < H^{mC}(qH)^{-\eta N}.
\]
Choose $L$ so $\eta N>mC+1$. This is at most
$(qH)^{-1}\le\|Y\|_\infty^{-1/L}$.
On an infinite subsequence we obtain a fixed relation $R(z)a=0$
with $R$ a nonzero row of integer polynomials of degree at most
$L$, by taking an integer normal of one proper rational subspace.

Choose $i$ with $R_i\ne0$. Eventually $R_i(z)\ne0$.
Deleting coordinate $i$ gives a vector $a'$ of height $1\le H'\le H$
and the fixed row $D'=(R_iD_j-D_iR_j)_{j\ne i}$ satisfying
\[
                 D'(z)a'=R_i(z)D(z)a\ne0 .
\]
Apply induction with $\eta/2$. The lower bound
$(H')^{2-m}(qH')^{-\eta/2}\ge H^{2-m}(qH)^{-\eta/2}$
contradicts the upper bound $O_R(H^{1-m}(qH)^{-\eta})$.
\end{proof}

In particular for degree at most $d$ and $P(z)\ne0$ we have
\begin{equation}\label{ev}
          |P(z)|\ge H(P)^{-d}(qH(P))^{-\eta}.
\end{equation}
At $x$ itself, for all nonzero such $P$,
\begin{equation}\label{typ}
                  |P(x)|\gg_{x,d,\eta} H(P)^{-d-\eta}.
\end{equation}
Here is a direct verification. For any rational $0<h<\eta$,
take the evaluation row with weight $d+h$ and the $d$ nonconstant
coefficient rows with weight $-1$. On every nonzero rational
$k$-plane the evaluation row is nonzero over $\Q(T)$, so one
can complete it using $k-1$ other rows. The sum $d+h-(k-1)$
is positive. The first case of the proof of Lemma~\ref{generic}
therefore excludes every nonzero solution of \eqref{weights}
for large $t$, on the same common full measure set. Take
$t=\lceil\log H(P)\rceil$, absorbing bounded heights by
transcendence and finiteness.

\section{Uniform estimates on shrinking intervals}
Keep $x,z,q$ as above. Fix $d\ge1$, $w\ge d$ and put
$r=q^{-w-1}$ and $I_q=[z-r,z+r]$, suppressing $p$.
\begin{lemma}\label{window}
For fixed $C,\nu>0$, all sufficiently large $t$ and $q$
(with independent lower thresholds), and all nonzero integer
$P$ of degree $\le d$ and height $H\le e^{Ct}$,
\[
                \sup_{I_q}|P|\ge H^{-w}e^{-\nu t}.
\]
\end{lemma}
\begin{proof}
Fix $K>C(d+2)+1$ and $0<\eta<1$ with $\eta(K+C+1)<\nu/4$.
If $\log q\ge Kt$, then
$|P(x)-P(z)|\ll_d H q^{-2}=o(H^{-d-\eta})$
uniformly by the choice of $K$. Use \eqref{typ} and
$H^{-\eta}\ge e^{-C\eta t}$.

Otherwise write $P(Y)=(qY-p)^a P_0(Y)$ with $P_0(z)\ne0$.
The cofactor is integral by primitivity and Gauss's lemma.
Its height $H_0$ satisfies $1\le H_0\le c_d H q^{-a}$.
Division by $Y-z$ takes successive sums of coefficients weighted
by powers of $z$, so each division costs at most a factor $d+1$.
Interpolation on $[-1,1]$ bounds the coefficient of $U^a$ in
$P(z+rU)$ by a constant times the supremum. Thus by \eqref{ev}
\[
  \sup_{I_q}|P|\gg_d (qr)^a |P_0(z)|
   \ge q^{-aw} H_0^{-d}(qH_0)^{-\eta}
   \gg_{d,w,\eta} H^{-w} e^{-\eta(K+C)t}.
\]
We used $H_0^{-d}\ge H_0^{-w}$ and $qr=q^{-w}$.
Both bounds imply the lemma by increasing the time threshold.
\end{proof}

\begin{lemma}\label{box}
Let $B$ be an integer $m\times k$ frame, $k\ge1$.
Put $D=[B]_k$ and let $B_I$ attain this maximum.
There is $0\ne a\in B\Z^k$ of height $H\le kD^{1/k}$.
For every real row $L$ of length $m$ one has
\[
 D |La|\le k H\max_{i\in I}|\det(B_I[i\leftarrow LB])|.
\]
\end{lemma}
\begin{proof}
The image $B_I\Z^k$ has index $D$ in $\Z^k$.
Two distinct points of $\{0,\ldots,\lfloor D^{1/k}\rfloor\}^k$
coincide modulo this image. Lift their difference through $B_I$
to get $a=Bv$. Every entry of $B B_I^{-1}$ has absolute value
at most one by row replacement and maximality. This proves the
height bound. Apply the same row formula to $LB B_I^{-1}a_I$.
\end{proof}

\begin{proposition}\label{tail}
Fix $\varepsilon>0$. For positive integers $t$ put
\[
 E_{\varepsilon,t}=\{y\in\R:\exists P\in\Z[Y]\setminus\{0\},
 \ \deg P\le d,\ H(P)\le e^t,\ |P(y)|\le e^{-(w+\varepsilon)t}\}.
\]
These sets are closed. For some $A,\beta>0$ and all sufficiently
large $t,q$ independently,
\[
           |I_q\cap E_{\varepsilon,t}|\le A e^{-\beta t}|I_q|.
\]
\end{proposition}
\begin{proof}
Closedness follows by finiteness at each time. Write $m=d+1$,
choose $\delta>0$ with $w\delta<\varepsilon/2$, and put
$N=(1+\delta)t$, $c=\min(\delta,\varepsilon-w\delta)>0$.
Use the $(m+1)\times m$ matrix
\[
           g(y)=\begin{pmatrix} e^{wN} L_y\\ e^{-N}\mathrm{Id}_m
                   \end{pmatrix},\qquad L_y=(1,y,\ldots,y^d).
\]
The coefficient column of a witness has image of norm at most
$e^{-ct}$. For each integer $m\times k$ frame $B$ set $D=[B]_k$.
If $D\ge e^{kN}$ the coefficient minors suffice to give
$[g(y)B]_k\ge1$. Otherwise use Lemma~\ref{box}.
The resulting $a$ satisfies $H\le k e^N\le e^{(2+\delta)t}$
for large $t$. Apply Lemma~\ref{window} to $L_y a$ with
$\nu=c/8$. The minors using the evaluation row give
\begin{align*}
 \sup_{I_q}[g(y)B]_k
 &\ge e^{(w+1-k)N}\frac{D}{kH}\sup_{I_q}|L_y a|\\
 &\gg_{d,w} e^{(w+1-k)N} D^{1-(w+1)/k}e^{-\nu t}
 \ \ge\ e^{-\nu t}
\end{align*}
where the last comparison concerns the expression after the
implicit constant, since $k\le w+1$ and $D<e^{kN}$.
Uniformly for large $t$ this is at least $\rho^k$ for
$\rho=e^{-ct/4}$. Apply Proposition~\ref{qnd} with
$\theta=e^{-ct/2}$. The quotient decays exponentially.
\end{proof}

\section{Passing from typical points to one prescribed exponent}
\begin{proof}[Proof of Proposition~\ref{target}]
Let $G\subset(0,1)$ be a measurable full measure set of
transcendental points in the common set of the proof of Lemma~\ref{generic}. Each of these
eventually avoids $E_{1/i,t}$ for each fixed positive integer
$i$, by \eqref{typ} with $\eta<1/i$. Enumerate the real
algebraic numbers as $\alpha_1,\alpha_2,\ldots$.
Start with a compact interval $J_0\subset(0,1)$ of positive length.

At the end of step $j$ maintain an interval $J_j$ of positive
length, integers $T_i$ for $1\le i\le j$, and a point
$x_j\in G\cap\operatorname{int}J_j$ missing every $E_{1/i,t}$
for $i\le j$ and $t\ge T_i$. In addition require the
\emph{whole} closed $J_j$ to miss $\alpha_j$ and each
$E_{1/i,t}$ with $i\le j$ and $T_i\le t\le j$.
Take any $x_0\in G\cap\operatorname{int}J_0$.

At step $j$ set $x=x_{j-1}$ and choose $T_j$ so that $x$
also misses the new tail for $i=j$.
For this fixed $x$, sum the bounds of
Proposition~\ref{tail} over $i\le j$ and $t\ge M$, taking $M>j$
large enough that the total is less than $|I_q|/3$ for every
sufficiently large admissible $q$. The finitely many closed sets
with $i\le j$ and $T_i\le t<M$ all miss $x$, as does $\{\alpha_j\}$.
All sufficiently late $I_q$ lie in the interior of $J_{j-1}$
and miss these sets, since $|z-x|+r\to0$. The irrational $x$
has arbitrarily late reduced approximants of error $\le q^{-2}$
by Dirichlet's theorem. Choose such an $I_q$ with $q$ larger
than all previous denominators and set $J_j=I_q$. After all the exclusions
more than half of this interval survives, so we may choose
$x_j$ as required since $G$ has full measure and the endpoints
have measure zero.

The nested intervals have a unique common point $\xi$. It is
transcendental, satisfies (i) at the recorded denominators, and
misses every $E_{1/i,t}$ for $t\ge T_i$ by taking $j\ge\max(i,t)$.
For (ii) choose $1/i<\eta$ and $t=\lceil\log H\rceil$.
For large $H$, $(w+1/i)t<(w+\eta)\log H$, as required.
\end{proof}

\paragraph{Formalization and provenance.}
Theorem~\ref{main} is proved as
\texttt{BLSpectrum.bugeaud\_laurent} in Lean 4.35.0 with mathlib
v4.35.0. The definitions $\mathsf F_d$, $\mathsf E_d$ and the
three clauses correspond to \texttt{Frequent}, \texttt{ExactOrder}
and \texttt{SpectrumProblem}. The formal proof uses a subsequence
argument for the fixed relation and a Baire argument for the final
selection. Its intermediate steps need not match the exposition.
The Lean sources and instructions are available at
\href{\ProofURL}{\texttt{woznickiainslie141-dot/bugeaud-laurent-lean}}
(commit \href{\ProofURL}{\texttt{43d9d451ea8c}}).

Cheng Huang selected the problem and reviewed the content of
the main theorem and the scope of the Lean checks.
OpenAI Codex (GPT-6.3 Astra) developed the main arguments,
drafted the paper and produced the Lean formalization.
No independent, step-by-step human verification of the proofs is claimed.


\begin{thebibliography}{10}
\bibitem{BL} Y. Bugeaud and M. Laurent,
\href{https://arxiv.org/abs/math/0611354}{\emph{Exponents of Diophantine approximation}}, Diophantine Geometry,
CRM Series 4 (2007), 101--121.
\bibitem{B} Y. Bugeaud,
\href{https://doi.org/10.5802/aif.2580}{\emph{On simultaneous
rational approximation to a real number and its integral powers}},
Ann. Inst. Fourier 60 (2010), 2165--2182.
\bibitem{Sch} J. Schleischitz,
\href{https://arxiv.org/abs/1409.1472}{\emph{On the spectrum of
Diophantine approximation constants}}, Mathematika 62 (2016), 79--100.
\bibitem{BB} D. Badziahin and Y. Bugeaud,
\href{https://nyjm.albany.edu/j/2020/26-19v.pdf}{\emph{On simultaneous rational approximation to a real number and
its integral powers, II}}, New York J. Math. 26 (2020), 362--377.
\bibitem{BY} V. Beresnevich and L. Yang,
\href{https://arxiv.org/abs/2105.13872}{\emph{Khintchine's
theorem and Diophantine approximation on manifolds}},
Acta Math. 231 (2023), 1--30.
\bibitem{SST} D. Schindler, R. Srivastava and N. Technau,
\href{https://arxiv.org/abs/2310.03867}{\emph{Rational points
near manifolds, homogeneous dynamics, and oscillatory integrals}},
Corollary 1.15.
\bibitem{BS} D. Badziahin and N. Shulga,
\href{https://arxiv.org/abs/2608.25335}{\emph{Simultaneous
Diophantine approximation on the three-dimensional Veronese curve:
the complete Hausdorff dimension story}}, August 2026.
\bibitem{K} D. Kleinbock,
\href{https://arxiv.org/abs/math/0508517}{\emph{An extension of
quantitative nondivergence and applications to Diophantine
exponents}}, Trans. Amer. Math. Soc. 360 (2008), 6497--6523.
\end{thebibliography}
\end{document}